\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\ifdefined\pdfgentounicode
  \input{glyphtounicode}\pdfgentounicode=1
\fi
\usepackage{aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A calibrated Jordan-block crossover for the Aluthge transform},
 pdfauthor={Robert Barritz},pdfsubject={Preprint; Version 2; 27 October 2026},
 pdfkeywords={Aluthge transform, Jordan blocks, crossover, candidate theorem}}
\usepackage{enumitem}
\newcommand{\C}{\mathbb C}
\newcommand{\GL}{\mathrm{GL}}

\newcommand{\eps}{\varepsilon}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\up}{up}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\PaperTitle{A calibrated Jordan-block crossover\\for the Aluthge transform}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{2}
\PaperEditionDate{27 October 2026}
\begin{document}
\PaperTitleBlock
\begin{abstract}
We present a candidate crossover law for the ordinary half Aluthge iteration
near a change of nilpotent Jordan type. Two Jordan blocks of fixed sizes
$p,q$ are joined by a positive link $\eps$. At iteration number
$m\asymp\eps^{-4/(p+q)}$, a specified moving triangular representative has
a limiting $\sqrt m$-scaled profile, uniformly on compact positive crossover
windows. Its first-link energies follow a positive nearest-neighbor system,
with entrance coefficient $[2^{p+q-2}(p-1)!(q-1)!]^{-1}$ in the original
link convention. The Frobenius-energy consequence applies to the actual
Aluthge iterates. The argument combines an all-later-time intrinsic
discrete-to-flow comparison, the full real triangular boundary spectrum,
dominant-mode passage and exact entrance calibration.
\end{abstract}
\PaperAssuranceStatus{Under AIM-R v2.6 Accepted, the principal crossover
result (Theorem 2.1) has candidate status. A complete proposed analytical
proof and documented adversarial AI review are supplied, but the
established-status verification threshold has not been met. The result
concerns fixed block sizes, unit internal links and one positive real
joining link; the matrix profile uses the specified moving triangular gauge.}

\section{Introduction}
For an invertible matrix $T=U|T|$, where $|T|=(T^*T)^{1/2}$, its ordinary
half Aluthge transform is
\[
 \Delta(T)=|T|^{1/2}U|T|^{1/2}=|T|^{1/2}T|T|^{-1/2}.
\]
The iterates of every finite matrix converge to a normal matrix
\cite{APS}. In particular, a unipotent matrix converges to the identity.
Qualitative convergence does not describe the transition caused by a small
link that changes the Jordan type while leaving every eigenvalue equal to
one. The question here is how that link selects a transition time and a
normalized profile.

We consider exactly two blocks with unit internal links, connected by a
positive real link. The proposed law is valid for every fixed pair of block
sizes. It identifies both the exponent of the transition scale and the
normalization of its entrance; an unspecified time translation of a
continuous trajectory would not give the same assertion. The limiting
Frobenius energy is invariant under the moving unitary gauge and supplies
a direct observable of the transition.

The tools have substantial precedents. Two-by-two Aluthge formulas and their
convergence consequences are classical \cite{Takasaki}; the elementary
two-by-two case below is a consistency check. Continuous nilpotent cores
and their $\mathfrak{sl}_2$ geometry belong to moment-map theory \cite{SV}.
Contractivity of exact convex gradient flow on a Hadamard manifold is
standard \cite[Appendix A, Lemma A.2]{GRS}. Izumi's approximation of continuous
Aluthge flow uses a shrinking transform parameter and compact physical-time
intervals \cite[Proposition A.1]{Izumi}. Here the transform parameter is fixed
at one half and the relevant iteration interval diverges as the initial
link tends to zero. Antezana--Lim develop inverse and twisted-transform
dynamics \cite{AL}; their general directions and fixed-matrix results do not
supply the quantitative joint limit considered here. The accompanying source
comparison records the inspected statements and literature-assessment limits.

The concrete mechanism is a uniform reduction for this discrete family.
Removing a commuting square root from its conjugator produces a quadratic
Hermitian generator with a summable intrinsic error. Exact-flow contraction
controls all later times, independently of the weak link and the condition
number of an accumulated conjugator. Positive upper representatives turn this
into comparison of entries in the same gauge. A simple dominant boundary
eigenvalue selects the reference orbit, and two exact telescoping identities
fix the entrance coefficient. Subordinate growing cross modes are included;
treating them as stable would be incorrect.

\section{The exact candidate crossover law}\label{sec:statement}
Let $J_s$ be the $s$-by-$s$ nilpotent Jordan matrix with unit first
superdiagonal, and let $E_{ij}$ denote a matrix unit. Fix integers $p,q\geq1$
and put $n=p+q$. For real $\eps>0$ set
\begin{equation}\label{eq:initial}
 T_0(\eps)=I_n+(J_p\oplus J_q)+\eps E_{p,p+1}.
\end{equation}
At every step use the unique upper triangular matrix $R_m$ with positive
diagonal satisfying
\begin{equation}\label{eq:gauge}
 R_m^*R_m=|T_m|,\quad
 T_{m+1}=R_mT_mR_m^{-1},\quad N_m=T_m-I_n.
\end{equation}
The matrices are real, upper triangular and unipotent. If
$R_m=V_m|T_m|^{1/2}$ is the polar decomposition, then
$T_{m+1}=V_m\Delta(T_m)V_m^*$. Unitary equivariance therefore shows
inductively that $T_m$ is unitarily similar to $\Delta^m(T_0)$, and
\begin{equation}\label{eq:energy-invariance}
 \norm{N_m}_F=\norm{\Delta^m(T_0)-I_n}_F.
\end{equation}
The unitary may depend on $m$ and $\eps$.
Unsubscripted matrix norms below are Frobenius norms; vector norms are
Euclidean and norms of linear maps are their induced operator norms.

For Hermitian $H$, let $\up(H)$ be its strictly upper part plus half its
diagonal. Write $[A,B]=AB-BA$, and let $*$ mean conjugate transpose. The
comparison equations are
\begin{equation}\label{eq:cubic}
 \dot Y=\frac18[\up([Y^*,Y]),Y],\qquad
 G(Z)=\frac Z2+\frac18[\up([Z^*,Z]),Z].
\end{equation}
Thus $Z(\tau)=\sqrt r\,Y(r-1)$, $\tau=\log r$, $r\geq1$, obeys $Z'=G(Z)$.
For positive $u=(u_1,\ldots,u_{n-1})$, let $W(u)$ have first links
$\sqrt{u_i}$ and all other entries zero.

\begin{theorem}[Candidate single-link crossover]\label{thm:main}
For the fixed $p,q$ there is a unique positive trajectory $u(x)$,
$0<x<\infty$, satisfying
\begin{equation}\label{eq:reference}
 \frac{du_i}{d\log x}
 =u_i\left(1+\frac{u_{i-1}-2u_i+u_{i+1}}8\right),\qquad u_0=u_n=0,
\end{equation}
with entrance conditions, as $x\downarrow0$,
\begin{align}
 u_i(x)&\longrightarrow4i(p-i)&& (1\leq i<p),\label{eq:left-entrance}\\
 u_{p+j}(x)&\longrightarrow4j(q-j)&& (1\leq j<q),\label{eq:right-entrance}\\
 \frac{u_p(x)}{x^{n/2}}&\longrightarrow C_{pq}^{2},\qquad
 C_{pq}^{2}=\frac{1}{2^{n-2}(p-1)!(q-1)!}.&&\label{eq:entrance-constant}
\end{align}
Empty index ranges are omitted and $0!=1$. For every compact
$K\subset(0,\infty)$, put $m=m_\eps(x)=\lfloor x\eps^{-4/n}\rfloor$.
As $\eps\downarrow0$,
\begin{equation}\label{eq:matrix-limit}
 \sup_{x\in K}\norm{\sqrt m\,N_m(\eps)-W(u(x))}_F\longrightarrow0.
\end{equation}
Consequently, with $\mathcal G_{pq}(x)=\sum_{i=1}^{n-1}u_i(x)$,
\begin{equation}\label{eq:energy-limit}
 \sup_{x\in K}\left|
 m\norm{\Delta^m(T_0(\eps))-I_n}_F^2-\mathcal G_{pq}(x)\right|
 \longrightarrow0.
\end{equation}
The reference curve has endpoint limits
\begin{equation}\label{eq:energy-endpoints}
 \mathcal G_{pq}(0+)=\frac23\{p(p^2-1)+q(q^2-1)\},\qquad
 \mathcal G_{pq}(\infty)=\frac23n(n^2-1).
\end{equation}
\end{theorem}

The quantifiers fix $p,q$ before taking $\eps\downarrow0$. The matrix limit
uses the exact moving gauge \eqref{eq:gauge}; only its energy consequence
is asserted for actual iterates in their original frame. Compact-window
uniformity excludes $x=0,\infty$. Equation~\eqref{eq:energy-endpoints}
concerns the reference curve and adds no endpoint-uniform discrete estimate.

The proof has three stages. Lemma~\ref{lem:transfer} compares the discrete
tail after fixed burn-in $M$ to \eqref{eq:cubic}, with error
$O((M+1)^{-1/2})$ uniform in $\eps$ and subsequent time.
Lemmas~\ref{lem:background} and~\ref{lem:spectrum} identify the incoming
equilibrium and its simple largest eigenvalue $n/4$. Dominant-mode passage
and endpoint-product calibration then select exactly the trajectory above.
The limit $\eps\downarrow0$ is taken for fixed $M$; afterwards $M\to\infty$
removes the comparison error.

\section{Uniform comparison with the cubic flow}\label{sec:transfer}

Fix the dimension $n$ and a number $\eps_0>0$. Constants in this section
may depend on these choices, but not on $0\leq\eps\leq\eps_0$.
All discrete matrices are in the upper triangular gauge specified in the
main statement. Write
\[
 C(N)=[N^*,N],\qquad E_m=\norm{N_m}_F^2.
\]
The reason to compare conjugating factors, rather than just matrix
increments, is that the connecting link can be much smaller than the
other entries. A summable error in the geometry of the conjugating group
will give a relative matrix estimate after any sufficiently large burn-in.

\begin{lemma}[Uniform decay]\label{lem:decay}
There are constants $\kappa,C>0$ such that
\begin{equation}\label{eq:discrete-decay}
 E_m-E_{m+1}\geq\kappa E_m^2,
 \qquad E_m\leq\frac{C}{m+1}.
\end{equation}
Moreover, for every $M\geq0$,
\begin{equation}\label{eq:energy-tails}
 \sum_{m\geq M}E_m^2\leq\frac{E_M}{\kappa},
 \qquad
 \sum_{m\geq M}E_m^{3/2}\leq\frac{2\sqrt{E_M}}{\kappa}.
\end{equation}
\end{lemma}

\begin{proof}
For one step put $T=I+N=UP$, where $P=|T|$, and let $E_+$ be the
energy after the step. Since $\tr T=n$ and similarity preserves trace,
the difference of the squared Frobenius norms of $T$ and its Aluthge
transform equals $E-E_+$. Direct multiplication gives
\[
 \norm{\Delta(T)}_F^2=\tr(PU^*PU),\qquad
 E-E_+=\frac12\norm{P-U^*PU}_F^2.
\]
Set $Q=U^*PU$ and $b=\norm{P}_{\mathrm{op}}$. The matrix $C(N)$ is
unitarily conjugate to $Q^2-P^2$, and
\[
 P^2-Q^2=P(P-Q)+(P-Q)Q,
 \qquad \norm{C(N)}_F\leq2b\norm{P-Q}_F.
\]
Consequently
\begin{equation}\label{eq:commutator-decay}
 E-E_+\geq\frac{\norm{C(N)}_F^2}{8b^2}.
\end{equation}
The unit sphere of strictly upper triangular matrices is compact, and
$C(N)=0$ on that sphere would make $N$ a nonzero normal nilpotent.
Thus, for some $c_n>0$,
\begin{equation}\label{eq:nilpotent-coercivity}
 \norm{C(N)}_F\geq c_n\norm{N}_F^2
 \quad\text{for every strictly upper triangular }N.
\end{equation}
The energy is nonincreasing, while
$b^2\leq\norm{T}_F^2=n+E\leq n+E_0$ and $E_0$ is uniformly bounded
on the specified family. This proves the first inequality in
\eqref{eq:discrete-decay}. Whenever both energies are positive,
\[
 \frac1{E_{m+1}}-\frac1{E_m}
 =\frac{E_m-E_{m+1}}{E_mE_{m+1}}\geq\kappa.
\]
This yields the stated decay. If an energy vanishes, every subsequent
energy vanishes and the same conclusions hold.

Summing $\kappa E_m^2\leq E_m-E_{m+1}$ proves the first tail bound.
For the second use, when $E_m>0$,
\[
 \kappa E_m^{3/2}
 \leq\frac{E_m-E_{m+1}}{\sqrt{E_m}}
 \leq2\bigl(\sqrt{E_m}-\sqrt{E_{m+1}}\bigr),
\]
and telescope. Zero terms cause no difficulty.
\end{proof}

We use the physical-time cubic equation
\begin{equation}\label{eq:comparison-cubic}
 Y'(t)=\frac18[\up(C(Y(t))),Y(t)].
\end{equation}
Here $\up$ retains the strict upper part and half the diagonal of a
Hermitian matrix. In particular $\up(C)+\up(C)^*=C$.

\begin{lemma}[Uniform transfer]\label{lem:transfer}
There are $M_0$ and constants independent of $\eps$ such that the
following holds. For $M\geq M_0$, let $Y(0)=N_M$ and let $Y$ solve
\eqref{eq:comparison-cubic}. It exists for every $t\geq0$, and there
is a number $D_M$, independent of $\eps$, with
\begin{equation}\label{eq:same-gauge-transfer}
 D_M\leq\frac{C}{\sqrt{M+1}},\qquad
 \norm{N_{M+k}-Y(k)}_F\leq C D_M\norm{Y(k)}_F
 \quad(k\geq0).
\end{equation}
A uniform choice of $D_M$ is given in \eqref{eq:tail-distance} below.
Also
\begin{equation}\label{eq:continuous-uniform-energy}
 \norm{Y(t)}_F^2\leq\frac{C}{M+t+1}\quad(t\geq0).
\end{equation}
The comparison uses the same positive-diagonal upper representatives on
both sides, so it controls entries as well as norms.
\end{lemma}

\begin{proof}
We first identify the local conjugating generator. For a strictly upper
triangular $N$ of small norm, let $R$ be the positive-diagonal upper
Cholesky factor of $|I+N|$, and put
\[
 h=(I+N)^{1/2},\qquad B=Rh^{-1}.
\]
The holomorphic square root $h$ is an upper triangular polynomial in $N$
with diagonal $I$. It commutes with $N$, so $B$ gives exactly the same
conjugation update as $R$. In particular $B$ is upper triangular with
positive diagonal. If $P=|I+N|$, then
\begin{equation}\label{eq:polar-generator-identity}
 |B|^2=h^{-*}Ph^{-1}.
\end{equation}
To compute its quadratic term set $S=N+N^*$ and $\rho=\norm{N}_F$.
The convergent matrix power series give
\begin{align*}
 P&=I+\frac12S+\frac12N^*N-\frac18S^2+O(\rho^3)\\
  &=I+\frac12(N+N^*)+
    \frac38N^*N-\frac18NN^*-
    \frac18\bigl(N^2+(N^*)^2\bigr)+O(\rho^3),\\
 h^{-1}&=I-\frac12N+\frac38N^2+O(\rho^3).
\end{align*}
Write $P_2=3N^*N/8-NN^*/8-(N^2+(N^*)^2)/8$.
The linear term in \eqref{eq:polar-generator-identity} is zero, and its
quadratic term is
\begin{align*}
 &P_2+\frac38\bigl(N^2+(N^*)^2\bigr)
  -\frac14\bigl(N^*(N+N^*)+(N+N^*)N\bigr)+\frac14N^*N\\
 &\hspace{30mm}=\frac18(N^*N-NN^*).
\end{align*}
It follows that
\begin{equation}\label{eq:polar-generator-expansion}
 A(N):=\log|B|=\frac1{16}C(N)+O(\rho^3).
\end{equation}
All remainders here are uniform on one fixed small norm ball. Indeed the
matrix functions in question are real analytic there, and the calculation
uses no inverse of an individual entry or minor.

We next specify the geometric comparison. Let
\[
 X=K\backslash\GL_n(\C),\qquad K=\mathrm{U}(n),
\]
with its canonical Hadamard metric, normalized so
that a Hermitian tangent $H$ at $KI$ has norm $\norm{H}_F$. Its geodesics
through $Kg$ have the form $K\exp(tH)g$, and its distance is
\begin{equation}\label{eq:quotient-distance}
 d(Kg,Kh)=\left(\sum_{i=1}^n
      \log^2\sigma_i(hg^{-1})\right)^{1/2},
\end{equation}
where $\sigma_i$ are singular values. For a fixed nilpotent matrix $N_*$,
the function
\[
 f_{N_*}(Kg)=\frac1{32}\norm{gN_*g^{-1}}_F^2
\]
is well defined. It is geodesically convex: diagonalizing a Hermitian
$H$, and writing $Z=gN_*g^{-1}$ in that eigenbasis, gives
\[
 f_{N_*}(K\exp(tH)g)
    =\frac1{32}\sum_{i,j}|Z_{ij}|^2
                    e^{2t(H_{ii}-H_{jj})}.
\]
Its derivative at $t=0$ is $-\tr(HC(Z))/16$. Thus its negative gradient
flow has a horizontal lift
\begin{equation}\label{eq:horizontal-flow}
 g'(t)=\frac1{16}C(Z(t))g(t),\qquad
 Z(t)=g(t)N_*g(t)^{-1}.
\end{equation}
Along this flow
\begin{equation}\label{eq:horizontal-energy}
 \frac{d}{dt}\norm{Z(t)}_F^2
      =-\frac18\norm{C(Z(t))}_F^2.
\end{equation}
This identity bounds $Z$, and the resulting bounded coefficient in
\eqref{eq:horizontal-flow} bounds $g$ and $g^{-1}$ on every finite time
interval. Hence the flow exists for all positive times.

The exact gradient-flow semigroup, denoted by $S_t$, is nonexpansive.
For clarity, this is the convex-flow contraction used in
\cite[Appendix A, Lemma A.2]{GRS}. It also follows directly from the two
convexity inequalities. If $x(t),y(t)$ are two negative-gradient curves,
write $\log_x y$ for the tangent of the joining geodesic. First variation
and geodesic convexity imply
\begin{align*}
 \frac{d}{dt}\frac12d(x,y)^2
 &=\langle\log_x y,\operatorname{grad}f(x)\rangle
   +\langle\log_y x,\operatorname{grad}f(y)\rangle\\
 &\leq f(y)-f(x)+f(x)-f(y)=0.
\end{align*}
Only the exact flow is used in this assertion.

Here is a local defect estimate for the actual time-ordered flow. Start
\eqref{eq:horizontal-flow} at $g(0)=I$ and $Z(0)=N$, and write its
propagator as $\Phi$. Put $H(t)=C(Z(t))/16$ and $H_0=H(0)$.
By \eqref{eq:horizontal-energy}, $\norm{Z(t)}_F\leq\rho$. Consequently,
for $0\leq t\leq1$,
\[
 \norm{H(t)}_{\mathrm{op}}\leq\frac{\rho^2}{8},\qquad
 \norm{Z'(t)}_F\leq\frac{\rho^3}{4},\qquad
 \norm{H'(t)}_F\leq\frac{\rho^4}{16}.
\]
The last bound follows by differentiating the four products in $C$:
$\norm{C'(Z(t))}_F\leq4\rho\norm{Z'(t)}_F$.
In particular the whole unit step stays in the same norm ball.
Variation of constants for the actual propagator gives
\[
 \Phi(t)-e^{tH_0}
 =\int_0^t e^{(t-s)H_0}\bigl(H(s)-H_0\bigr)\Phi(s)\,ds.
\]
Since $\norm{\Phi(s)}_{\mathrm{op}}\leq e^{s\rho^2/8}$, this yields
\begin{equation}\label{eq:time-ordered-defect}
 \norm{\Phi(1)e^{-H_0}-I}_F
       \leq e^{\rho^2/4}\frac{\rho^4}{32}.
\end{equation}
No Hermitian logarithm of $\Phi(1)$, or commutativity of its generators,
has been assumed.

If $\norm{Q-I}_{\mathrm{op}}\leq1/2$, every singular value of $Q$ is
between $1/2$ and $3/2$. The scalar bound
$|\log s|\leq2|s-1|$ on this interval therefore gives
\[
 d(KI,KQ)\leq2\sqrt n\norm{Q-I}_{\mathrm{op}}
              \leq2\sqrt n\norm{Q-I}_F.
\]
Applied to \eqref{eq:time-ordered-defect}, it proves
$d(Ke^{H_0},K\Phi(1))\leq C\rho^4$.
The polar decomposition of $B$ gives $KB=Ke^{A(N)}$.
Moreover, the identity
\[
 e^A-e^{H_0}
 =\int_0^1 e^{(1-s)A}(A-H_0)e^{sH_0}\,ds
\]
together with \eqref{eq:polar-generator-expansion} and the same local
distance bound proves
\begin{equation}\label{eq:one-step-defect}
 d(KB,K\Phi(1))\leq C(\rho^3+\rho^4).
\end{equation}

The constant does not depend on an accumulated conjugating lift. In
fact right translation by $g^{-1}$ is an isometry of $X$, and, if
$N=gN_*g^{-1}$,
\[
 f_{N_*}(Kag)=f_N(Ka).
\]
It sends the discrete endpoint $KBg$ and the exact-flow endpoint
$K\Phi(1)g$ to the two endpoints in \eqref{eq:one-step-defect}.
This explains explicitly why the condition number of $g$ does not enter.

Now fix $M$ large enough that Lemma~\ref{lem:decay} puts every later
discrete matrix in the preceding small ball. Let $g_0=I$ and form the
upper triangular products $g_{j+1}=B(N_{M+j})g_j$. Then
$N_{M+j}=g_jN_Mg_j^{-1}$. For $x_j=Kg_j$, the local estimate gives
\[
 d(x_{j+1},S_1x_j)
 \leq C\bigl(E_{M+j}^{3/2}+E_{M+j}^2\bigr).
\]
Starting $y_j=S_jx_0$, exact-flow contraction and the triangle inequality
give by induction
\begin{equation}\label{eq:tail-distance}
 d(x_k,y_k)
 \leq C\sum_{j=0}^{k-1}
          \bigl(E_{M+j}^{3/2}+E_{M+j}^2\bigr)
 \leq\frac{C}{\sqrt{M+1}}=:D_M.
\end{equation}
The last choice of $D_M$ is uniform in $\eps$.

It remains to convert this quotient estimate to the specified triangular
gauge. Take the positive-diagonal QR factorization of the horizontal
lift of $y(t)$, say $g(t)=U(t)h(t)$ with $h(0)=I$. Then
$Y(t)=h(t)N_Mh(t)^{-1}$ is upper triangular. To identify its equation,
put $\Xi=C(Y)/16$. The logarithmic derivative of $h$ is
$\Xi-U^*U'$. Its lower entries vanish, so the skew-Hermitian matrix
$U^*U'$ has lower part equal to that of $\Xi$, upper part equal to
the negative of that of $\Xi$, and zero diagonal. It follows that
\[
 h'h^{-1}=\frac1{16}\diag C(Y)
               +\frac18\bigl(\text{strict upper part of }C(Y)\bigr)
           =\frac18\up(C(Y)).
\]
This proves \eqref{eq:comparison-cubic}. In the real setting the same
factorization and calculation use orthogonal $U$.

Both $h(k)$ and $g_k$ are upper triangular with positive diagonal. Set
$Q=h(k)g_k^{-1}$, so that $Y(k)=QN_{M+k}Q^{-1}$. By
\eqref{eq:quotient-distance} and \eqref{eq:tail-distance},
$|\log\sigma_i(Q)|\leq D_M$ for all $i$, whence
\[
 \norm{Q^*Q-I}_{\mathrm{op}}\leq e^{2D_M}-1.
\]
For $M$ sufficiently large the right side is small. The unique
positive-diagonal upper Cholesky factor of $Q^*Q$ is $Q$ itself, and
Cholesky factorization is locally Lipschitz at $I$. This can be seen
directly from its recursion: each diagonal entry is a positive square
root near $1$, and each upper entry is obtained by division by such a
diagonal entry. Thus its finitely many derivatives are bounded on a
fixed neighborhood of $I$. Hence
\[
 \norm{Q-I}_{\mathrm{op}}+\norm{Q^{-1}-I}_{\mathrm{op}}
       \leq C D_M.
\]
Writing $N_{M+k}=Q^{-1}Y(k)Q$ now gives
\[
 \norm{N_{M+k}-Y(k)}_F
 \leq\bigl(\norm{Q^{-1}-I}_{\mathrm{op}}\norm Q_{\mathrm{op}}
                 +\norm{Q-I}_{\mathrm{op}}\bigr)\norm{Y(k)}_F,
\]
which is \eqref{eq:same-gauge-transfer}.

Finally, the cubic flow stays strictly upper triangular and
\[
 \frac{d}{dt}\norm{Y}_F^2
   =-\tr\!\left(\frac{\up(C(Y))+\up(C(Y))^*}{8}\,C(Y)\right)
   =-\frac18\norm{C(Y)}_F^2.
\]
In particular, if $E_Y=\norm{Y}_F^2$, then
$E_Y'\leq-c_n^2E_Y^2/8$. The coercivity estimate
\eqref{eq:nilpotent-coercivity} and
$\norm{Y(0)}_F^2=E_M\leq C/(M+1)$ imply
$\norm{Y(t)}_F^2\leq C/(M+t+1)$ by integration of the reciprocal
energy inequality. This also proves global existence directly in the
upper triangular equation and completes the proof.
\end{proof}

The same-gauge estimate is used with $M$ fixed while $\eps$ tends to
zero. Only afterwards will $M$ tend to infinity. It is this order, rather
than a choice of burn-in depending on the weak link, that makes the
comparison compatible with the crossover limit.

\section{Block profiles and the boundary spectrum}
\label{sec:background}

The comparison flow has a fixed profile on each isolated Jordan block.
These balanced nilpotent profiles and their representation-theoretic
interpretation are classical; see, for example, \cite{SV}. We give the
argument in our triangular normalization, because both its coefficient
and the stability of the omitted matrix entries matter in the passage
between two blocks. All matrices in this section are real.

For a strictly upper triangular matrix $Y$, set
\[
 C(Y)=Y^\top Y-YY^\top,
 \qquad Y'=\frac18[\up(C(Y)),Y].
\]
For $s\geq1$ define
\[
 W_s=2\sum_{i=1}^{s-1}\sqrt{i(s-i)}\,E_{i,i+1},
 \qquad H_s=\diag(s-1,s-3,\ldots,1-s),
\]
with $W_1=0$. The change of variables
$r=t+1$, $\tau=\log r$, and $Z(\tau)=\sqrt r\,Y(r-1)$ gives
\begin{equation}
 Z'=G(Z):=\frac12Z+\frac18[\up(C(Z)),Z].
 \label{eq:rescaled-cubic}
\end{equation}

\begin{lemma}[Isolated block profile]\label{lem:background}
Suppose $s\geq2$ and $Y(0)$ is real strictly upper triangular with
$Y_{i,i+1}(0)>0$ for $1\leq i<s$. The triangular cubic flow exists for all
$t\geq0$, preserves these positive first links, and satisfies
\[
 \sqrt t\,Y(t)\longrightarrow W_s.
\]
Moreover, for every $0<\delta<1$, its rescaling above satisfies
$\norm{Z(\tau)-W_s}=O(e^{-\delta\tau})$ as $\tau\to\infty$.
For $s=1$ the corresponding solution is identically zero.
\end{lemma}

\begin{proof}
Write $E=\norm{Y}^2$, $a_i=Y_{i,i+1}$, and put
\[
 d_i=i(s-i),\qquad S=\sum_{i=1}^{s-1}d_i=\frac{s(s^2-1)}6,
 \qquad B(Y)=\sum_{i<j}(j-i)|Y_{ij}|^2.
\]
Taking the Frobenius inner product of the equation with $2Y$ gives
\begin{equation}
 E'=-\frac18\norm{C(Y)}^2,
 \qquad
 \frac{a_i'}{a_i}=\frac{C(Y)_{ii}-C(Y)_{i+1,i+1}}{16}.
 \label{eq:block-energy-links}
\end{equation}
For the first identity, cyclicity of the trace gives
$2\langle Y,[\up(C),Y]\rangle=-\norm C^2$.
The second identity follows because the first superdiagonal of a
commutator of two upper triangular matrices uses only their diagonal
entries and the first links. Thus positive links cannot vanish in finite
time. Energy decrease and polynomial ODE continuation give global existence.

On the unit sphere of strictly upper triangular matrices the continuous
function $\norm{C(Y)}$ has a positive minimum: its zero set consists of
normal nilpotent matrices and hence contains only zero. Homogeneity and
an upper commutator bound therefore give constants $c_1,c_2>0$ such that
\[
 c_1E^2\leq -E'\leq c_2E^2.
\]
Consequently $E(t)$ is bounded above and below by positive multiples of
$(1+t)^{-1}$.

The scale-invariant positive quantity
\[
 h(Y)=\frac{\prod_{i=1}^{s-1}a_i^{2d_i}}{E^S}
\]
is at most one, since $a_i^2\leq E$. The identities
$d_i-d_{i-1}=s+1-2i$, with $d_0=d_s=0$, imply
\[
 \tr(H_sC(Y))=-2B(Y),\qquad \norm{H_s}^2=2S.
\]
Telescoping the second equation in \eqref{eq:block-energy-links} yields
\begin{equation}
 (\log h)'=
 \frac18\left(\frac{S\norm{C(Y)}^2}{E}-2B(Y)\right)\geq0.
 \label{eq:block-flag-drift}
\end{equation}
Indeed, Cauchy--Schwarz and $B(Y)\geq E$ give
\[
 S\norm{C(Y)}^2\geq2B(Y)^2\geq2EB(Y).
\]
No small first link has been used as a denominator in an error estimate:
the identities here are exact.

To justify passage from this drift to a profile, normalize
$A(t)=Y(t)/\sqrt{E(t)}$ and define on its compact unit sphere
\[
 g(A)=\frac{S\norm{C(A)}^2-2B(A)}8\geq0.
\]
Equation \eqref{eq:block-flag-drift} reads $(\log h)'=E g(A)$.
Since $\log h$ increases and is bounded above,
\[
 \int_0^\infty E(t)g(A(t))\,dt<\infty.
\]
The cubic flow and \eqref{eq:block-energy-links} give
$\norm{A'(t)}=O(E(t))$. In logarithmic time $\tau=\log(1+t)$,
$A$ therefore has bounded speed, because $(1+t)E(t)$ is bounded.
The same factor has a positive lower bound, so
$\int_0^\infty g(A(\tau))\,d\tau<\infty$.
The polynomial $g$ is Lipschitz on this compact sphere; hence
$g(A(\tau))$ is uniformly continuous. If it repeatedly exceeded a fixed
positive number, bounded speed would give disjoint intervals of a fixed
positive length on which it stayed bounded below, contradicting this
integrability. Thus $g(A(t))\to0$.

Equality in the two inequalities preceding the definition of $g$, with
$\norm A=1$, requires
\[
 B(A)=1,\qquad C(A)=-H_s/S.
\]
The first condition makes every superdiagonal above the first vanish.
For the remaining entries the second condition says
\[
 |A_{i,i+1}|^2-|A_{i-1,i}|^2=(s+1-2i)/S,
 \qquad |A_{0,1}|=|A_{s,s+1}|=0.
\]
Therefore $|A_{i,i+1}|^2=d_i/S$. Positivity of the first links selects
their positive square roots. Every accumulation point of $A$ is this
same matrix, so $A$ converges to it. In particular
$\norm{C(A)}^2\to2/S$, and
\[
 (E^{-1})'=\frac18\norm{C(A)}^2\longrightarrow\frac1{4S}.
\]
It follows that $tE(t)\to4S$ and $\sqrt t\,Y(t)\to W_s$.
The exponential assertion follows from the internal spectral estimate
in Lemma~\ref{lem:spectrum}; its short stability argument is given
immediately after that lemma. That estimate is a direct calculation
independent of the convergence just proved.
\end{proof}

\begin{lemma}[Full real triangular spectrum]\label{lem:spectrum}
Let $p,q\geq1$, $n=p+q$, and $P=W_p\oplus W_q$. Then $P$ is an
equilibrium of $G$ on the real strictly upper triangular matrices.
The differential $DG(P)$ is self-adjoint for the Frobenius inner product.
The cross-block eigenvalues of $DG(P)$, counted with multiplicity, are
\begin{equation}
 \lambda(\ell,j)=\frac12-
 \frac{\ell(\ell+2)-j^2-4j}{8},
 \quad
 \begin{cases}
 \ell=n-2,n-4,\ldots,|p-q|,\\
 j=\ell,\ell-2,\ldots,-\ell.
 \end{cases}
 \label{eq:boundary-spectrum}
\end{equation}
For an internal block of size $s\in\{p,q\}$ the eigenvalues are
$\lambda(\ell,-2d)$ for
$1\leq d<s$ and $\ell=2d,2d+2,\ldots,2s-2$; all are at most $-1$.
The full differential has no zero eigenvalue. Its largest eigenvalue
is the simple value $\gamma=n/4$, with eigenvector $E_{p,p+1}$;
every other cross-block eigenvalue is at most $\gamma-1/2$.
\end{lemma}

\begin{proof}
Put $E_s=W_s/2$. Direct multiplication gives
\[
 [E_s,E_s^\top]=H_s,\qquad
 [H_s,E_s]=2E_s,\qquad[H_s,E_s^\top]=-2E_s^\top.
\]
These identities show $G(W_s)=0$ and hence $G(P)=0$.
For a real perturbation $X$, product differentiation gives
\begin{align*}
 DC(P)[X]&=P^\top X+X^\top P-PX^\top-XP^\top,\\
 DG(P)[X]&=\frac12X+
 \frac18\bigl([\up(DC(P)[X]),P]+[\up(C(P)),X]\bigr).
\end{align*}

First embed an arbitrary real $p$-by-$q$ matrix $X$ in the upper-right
block. Write $A=E_p$ and $B=E_q$ and define operators on this rectangular
matrix space by
\[
 DX=A^\top X-XB^\top,
 \qquad D^*X=AX-XB,
 \qquad QX=-H_pX+XH_q.
\]
Here $D^*$ is the Frobenius adjoint. The upper-right block of $DC(P)[X]$
is $2DX$, its lower-left block is the transpose, and its diagonal blocks
are zero. Since $\up(C(P))=-2\diag(H_p,H_q)$, the two differentiated
commutators have upper-right blocks $-4D^*DX$ and $2QX$, respectively.
Thus the cross-block differential is
\begin{equation}
 L=\frac12I-\frac12D^*D+\frac14Q.
 \label{eq:spectral-operator}
\end{equation}
Both $D^*D$ and $Q$ are self-adjoint, so $L$ is self-adjoint.
For example, expanding this expression gives
\[
 LX=\frac12X+
 \frac{A^\top AX-3AA^\top X-3XB^\top B+XBB^\top}{4}
 +\frac{A^\top XB+AXB^\top}{2},
\]
so the off-diagonal transverse entries have been retained.

The operator signs can be checked without a representation convention.
For $L_MX=MX$ and $R_MX=XM$, one has
$[L_M,L_N]=L_{[M,N]}$ and $[R_M,R_N]=-R_{[M,N]}$;
left and right multiplication commute. Consequently
\[
 [D,D^*]=Q,\qquad [Q,D]=2D,\qquad[Q,D^*]=-2D^*.
\]
Also $Q=Q^*$, so the ladder decomposition is orthogonal.
To recall it explicitly, take a highest-weight vector $v$ with
$Dv=0$ and $Qv=\ell v$. For $v_k=(D^*)^kv$, induction in these
commutators gives
\[
 Qv_k=(\ell-2k)v_k,\qquad
 Dv_k=k(\ell-k+1)v_{k-1},\qquad
 D^*Dv_k=k(\ell-k+1)v_k.
\]
Moreover
$\norm{v_{k+1}}^2=(k+1)(\ell-k)\norm{v_k}^2$,
so the ladder has $k=0,\ldots,\ell$. Its orthogonal complement is
invariant under $D,D^*,Q$, and repeating the construction exhausts the
space. The possible highest weights and their multiplicities here are
given by the elementary character identity
\[
 \chi_{p-1}(z)\chi_{q-1}(z)
 =\sum_{a=0}^{\min(p,q)-1}\chi_{n-2-2a}(z),
 \qquad \chi_b(z)=z^b+z^{b-2}+\cdots+z^{-b}.
\]
Indeed, the coefficient on the left counts pairs of weights with a given
sum, and equals the number of displayed ladders containing that weight.
The $Q$-weights have precisely this product character because each
factor's weights are symmetric under sign. Thus each listed $\ell$
occurs once. Substituting $j=\ell-2k$ in
\eqref{eq:spectral-operator} proves \eqref{eq:boundary-spectrum}, since
$D^*D$ has eigenvalue $k(\ell-k+1)$.

For clarity about the internal blocks, do the preceding ladder
decomposition first on the \emph{full} matrix space of a size-$s$ block,
with $D X=E_s^\top X-XE_s^\top$, $D^*X=E_sX-XE_s$ and
$QX=-H_sX+XH_s$. If $X$ is strictly upper triangular, then $DX$ is
upper triangular, possibly including its diagonal, and
\[
 DC(W_s)[X]=2(DX+(DX)^\top),\qquad
 \up(DC(W_s)[X])=2DX.
\]
The second identity uses the real diagonal and our half-diagonal
convention for $\up$. The same differential calculation therefore gives
\eqref{eq:spectral-operator} on the strictly upper subspace.
The height-$d$ superdiagonal is the $Q$-weight space $j=-2d$.
The character decomposition on the full matrix space has
$\ell=0,2,\ldots,2s-2$, each once. Both $D^*D$ and $Q$ preserve their
weight spaces. Thus the strictly upper subspace, the sum of the negative
weight spaces, is invariant under the self-adjoint full-space operator $L$;
its restriction is therefore self-adjoint. In the orthogonal ladder
decomposition, each ladder with $\ell\geq2d$ meets the weight space
$j=-2d$ in exactly one line. On that line $D^*D$ has the ladder eigenvalue
computed above, so restriction to negative weights gives precisely the
stated internal eigenvalues and their multiplicities. This argument does not assert that
the strictly upper space is itself a module for $D$ and $D^*$: $D$ can
reach the diagonal. For $\ell\geq2d$,
\[
 \frac{(\ell+2d)(\ell-2d+2)}4\geq2d,
 \qquad \lambda(\ell,-2d)\leq\frac12-\frac32d\leq-1.
\]

Finally, in a cross ladder one can write
\[
 \lambda(\ell,\ell-2k)
 =\frac{\ell+2}{4}-\frac{k(\ell-k+2)}2.
\]
At $k=0$ the largest weight $\ell=n-2$ gives $n/4$, once;
smaller highest weights lose at least $1/2$. For $k\geq1$,
$k(\ell-k+2)\geq\ell+1$ and hence
$\lambda\leq-\ell/4$, so these modes cannot compete with the top.
The rectangular matrix $E_{p,1}$ is annihilated by $D$ and has
$Q$-weight $n-2$; it is the global matrix $E_{p,p+1}$.
A zero cross eigenvalue would require
\[
 (\ell+1)^2-(j+2)^2=1.
\]
The integer factorizations force $\ell=0,j=-2$, which is outside
$|j|\leq\ell$. There are thus no zero cross eigenvalues.
The two internal blocks and the cross block form invariant summands of
the full real strictly upper space. Together with the internal bound,
this proves hyperbolicity and all remaining assertions.
\end{proof}

To complete the exponential assertion of Lemma~\ref{lem:background},
its already proved convergence gives $Z(\tau)=W_s+v(\tau)$ with $v\to0$.
The internal differential just computed is self-adjoint and has spectrum
at most $-1$. Writing
$v'=L_sv+R(v)$, where $\norm{R(v)}\leq C\norm v^2$, variation of
constants on a tail where $\norm v\leq\eta$ gives
\[
 \norm{v(\tau)}\leq e^{-(\tau-T)}\norm{v(T)}
 +C\eta\int_T^\tau e^{-(\tau-\sigma)}\norm{v(\sigma)}\,d\sigma.
\]
Gronwall's inequality yields decay at rate $1-C\eta$; taking the tail
later proves every rate $\delta<1$. In particular the block-diagonal
background approaches $W_p\oplus W_q$ exponentially in logarithmic time.

The spectral statement concerns real triangular perturbations. It includes
subordinate growing cross modes: for example, at $(p,q)=(2,3)$ the cross
eigenvalues include $5/4$ and $3/4$. The passage argument must suppress the
second mode using the strict gap; it cannot treat every non-bridge entry
as stable. Nor does this calculation establish hyperbolicity for arbitrary
complex phase perturbations.

\section{Passage near the two-block profile and entrance calibration}
\label{sec:passage}

Fix $p,q$, put $n=p+q$ and $\gamma=n/4$, and write
$P=W_p\oplus W_q$ and $e=E_{p,p+1}$.  For a fixed integer $M$, let
$Y_{M,\eps}(k)$ denote the triangular cubic flow beginning at
$Y_{M,\eps}(0)=N_M(\eps)$.  We use the physical time and logarithmic time
\begin{equation}
 r=k+1,\qquad \tau=\log r,\qquad
 Z_{M,\eps}(\tau)=\sqrt r\,Y_{M,\eps}(r-1).
 \label{eq:rescaled-comparison}
\end{equation}
The rescaled field is autonomous:
\begin{equation}
 \frac{dZ}{d\tau}=G(Z),\qquad
 G(Z)=\frac Z2+\frac18[\up([Z^*,Z]),Z].
 \label{eq:passage-field}
\end{equation}
Lemma~\ref{lem:background} gives exponential convergence of
$Z_{M,0}$ to $P$.  The constants in the continuous passage argument may
depend on this fixed $M$; its entrance coefficient will be independent of
$M$.  The comparison error in Lemma~\ref{lem:transfer} is uniform in
$\eps$ and will be removed only after the limit $\eps\to0$.

\begin{lemma}[Passage along the strongest expanding direction]
\label{lem:strong-passage}
Let $F$ be a $C^2$ vector field on an open neighborhood of the compact
closure of a bounded forward $F$-trajectory $z_0(t)$, $t\geq0$, with
limiting equilibrium $v$.  Suppose
$z_0(t)-v=O(e^{-\delta t})$ for some $\delta>0$.  Assume that
$A=DF(v)$ has a simple real eigenvalue $\gamma>0$, with eigenvector $e$,
and every other eigenvalue has real part strictly below $\gamma$.
For a $C^2$ initial family with $z_{\eps=0}(0)=z_0(0)$, let $z_\eps(t)$
be the corresponding $F$-trajectories on their maximal forward existence
intervals. Thus $z_{\eps=0}(t)=z_0(t)$. Suppose their first variation
$V(t)=\left.\partial_\eps z_\eps(t)\right|_{\eps=0}$ satisfies
\begin{equation}
 e^{-\gamma t}V(t)\longrightarrow c e,\qquad c>0.
 \label{eq:first-variation-limit}
\end{equation}
Then, with $t_\eps=\gamma^{-1}\log(1/\eps)$,
$z_\eps(t_\eps+s)$ converges uniformly on compact $s$-intervals to the
unique trajectory $w_c$ having
\begin{equation}
 w_c(s)=v+c e^{\gamma s}e+O(e^{2\gamma s})\quad(s\to-\infty).
 \label{eq:strong-ancient-expansion}
\end{equation}
The conclusion holds on every compact interval on which $w_c$ extends.
Other expanding eigenvalues are allowed.
\end{lemma}

\begin{proof}
The spectral hypotheses imply $\|e^{At}\|\le K e^{\gamma t}$ for
$t\ge0$.  The coefficient error
$DF(z_0(t))-A$ is exponentially decaying and hence integrable.
Variation of constants followed by Gronwall's inequality therefore gives
the variational propagator estimate
\begin{equation}
 \|U(t,s)\|\le K_1 e^{\gamma(t-s)},\qquad t\ge s\ge0.
 \label{eq:passage-propagator}
\end{equation}
Indeed, after multiplication by $e^{-\gamma(t-s)}$, the integral
inequality has an integrable coefficient; its Gronwall factor is bounded
by $\exp(K\int_0^\infty\|DF(z_0(r))-A\|\,dr)$.

Set $d_\eps=z_\eps-z_0$.  In a fixed tube around the background orbit,
Taylor's formula gives
\[
 d_\eps'=DF(z_0(t))d_\eps+R(t,d_\eps),\qquad
 \|R(t,d)\|\le C\|d\|^2.
\]
The initial displacement is $O(\eps)$.  Using
\eqref{eq:passage-propagator} in the variation-of-constants formula,
the provisional bound $\|d_\eps(t)\|\le B\eps e^{\gamma t}$ gives a
quadratic contribution bounded by
\[
 C B^2\eps^2\int_0^t e^{\gamma(t-s)}e^{2\gamma s}\,ds
 \le \frac{CB^2}{\gamma}\eps^2e^{2\gamma t}.
\]
Choose $B$ larger than twice the linear bound and then choose $\eta>0$
small enough.  A first-exit argument closes the bound throughout the
interval $\eps e^{\gamma t}\le\eta$.  Applying the same propagator to
$d_\eps-\eps V$, whose initial value is $O(\eps^2)$, yields
\begin{equation}
 \|d_\eps(t)\|\le C_1\eps e^{\gamma t},\qquad
 \|d_\eps(t)-\eps V(t)\|\le C_2\eps^2e^{2\gamma t}.
 \label{eq:passage-bootstrap}
\end{equation}
Both estimates hold over the whole growing interval just specified,
with constants independent of $\eps$.

After the translation $t=t_\eps+s$, these bounds give boundedness and
equicontinuity on each sufficiently early compact $s$-interval.
Subsequential limits solve $w'=F(w)$, and
\eqref{eq:first-variation-limit} and \eqref{eq:passage-bootstrap}
give \eqref{eq:strong-ancient-expansion}.  To show uniqueness, put
$u=w-v$ and $R_0(u)=F(v+u)-Au$.  Every trajectory in this asymptotic
class satisfies
\begin{equation}
 u(s)=c e^{\gamma s}e+
       \int_{-\infty}^s e^{A(s-r)}R_0(u(r))\,dr.
 \label{eq:ancient-integral}
\end{equation}
For example, the initial remainder at time $r$ contributes at most
$K e^{\gamma(s-r)}O(e^{2\gamma r})$, which tends to zero as
$r\to-\infty$.  On an early half-line $s\le s_0$, the integral map is
a contraction in the norm $\sup_{s\le s_0}e^{-\gamma s}\|u(s)\|$,
on a fixed ball containing the leading term.  Its Lipschitz constant is
$O(e^{\gamma s_0})$, because $R_0$ is quadratic.  Thus the ancient
limit is unique.  In particular, any subordinate expanding homogeneous
mode is excluded by the remainder in
\eqref{eq:strong-ancient-expansion}; such modes were never assumed stable.
Every subsequence has the same limit.  Ordinary finite-time continuous
dependence extends convergence to each compact interval where $w_c$ exists.
\end{proof}

\subsection{First variation in the full triangular space}

For fixed $M$, the family $N_M(\eps)$ is real analytic near $\eps=0$.
All square roots and Cholesky factors are taken on the positive-definite
cone, and each finite sequence of updates is real analytic there.
Let $S=\diag(I_p,-I_q)$.  The initial family and the triangular update
are equivariant under conjugation by $S$, as is $G$.  Consequently
\[
 Z_{M,-\eps}(\tau)=S Z_{M,\eps}(\tau)S.
\]
Its first variation $V$ therefore has only the upper-right $p$ by $q$
block; the internal block variations vanish.

For a strictly upper triangular matrix $Z$, put $C(Z)=[Z^*,Z]$.
The first-superdiagonal entries of the field obey the exact identity
\begin{equation}
 G(Z)_{i,i+1}=Z_{i,i+1}
  \left(\frac12+\frac{C(Z)_{ii}-C(Z)_{i+1,i+1}}{16}\right).
 \label{eq:rescaled-first-link}
\end{equation}
Only the diagonal entries of $\up(C)$ contribute to this entry of the
commutator.  Write $Z_0=Z_{M,0}$, let $\ell(X)=X_{p,p+1}$, and set
$b(\tau)=\ell(V(\tau))$.  The background bridge is zero, so
\eqref{eq:rescaled-first-link} gives
\begin{equation}
 b'=a(\tau)b,\qquad
 a(\tau)=\frac12+
 \frac{C(Z_0(\tau))_{pp}-C(Z_0(\tau))_{p+1,p+1}}{16}
 =\gamma+O(e^{-\delta\tau}).
 \label{eq:bridge-variation}
\end{equation}
The initial bridge derivative is positive, since every exact discrete
first-link update multiplies that link by a ratio of positive diagonal
Cholesky entries.  Hence
\[
 e^{-\gamma\tau}b(\tau)\longrightarrow
 c_M=b(0)\exp\left(\int_0^\infty(a(s)-\gamma)\,ds\right)>0.
\]

It remains to control the other cross entries. Since $SZ_0(\tau)S=Z_0(\tau)$,
differentiating the $S$-equivariance of $G$ shows that $DG(Z_0(\tau))$
commutes with $X\mapsto SXS$. The $-1$ eigenspace of this conjugation is
the cross-block space, which is therefore invariant under every such
derivative. Set $A=DG(P)$ and
$A(\tau)=DG(Z_0(\tau))$ on this space.
Lemma~\ref{lem:spectrum} gives $Ae=\gamma e$.  Differentiating
\eqref{eq:rescaled-first-link} at a zero bridge shows, for every cross
matrix $X$, that $\ell A(\tau)X=a(\tau)\ell X$.  In particular,
$\ell A=\gamma\ell$.  Thus $H=\ker\ell$ is invariant under every
$A(\tau)$, and $Q=I-e\ell$ projects onto the complementary spectral
subspace of $A$.  Writing $V=b e+h$ gives
\[
 h'=A_H(\tau)h+b f(\tau),\qquad
 A_H(\tau)=A_H+O(e^{-\delta\tau}),\qquad
 f(\tau)=Q(A(\tau)-A)e=O(e^{-\delta\tau}).
\]
For every $0<\mu<1/2$, the spectral gap and the integrable coefficient
perturbation give
\[
 \|U_H(\tau,s)\|\le C_\mu e^{(\gamma-\mu)(\tau-s)}.
\]
It follows that
\[
 e^{-\gamma\tau}\|h(\tau)\|
 \le C_\mu e^{-\mu\tau}
   +C_\mu\int_0^\tau e^{-\mu(\tau-s)}e^{-\delta s}\,ds.
\]
Given $0<\rho<\min(\delta,1/2)$, choose $\mu$ with
$\rho<\mu<1/2$. The preceding estimate is then $O(e^{-\rho\tau})$.
The strict loss in $\rho$ accommodates a possible resonance in the
convolution; an endpoint bound can acquire a factor $\tau$.
We have established the full-space limit
\begin{equation}
 e^{-\gamma\tau}V(\tau)\longrightarrow c_M e.
 \label{eq:full-first-variation}
\end{equation}

\subsection{An exact product identity fixes the entrance coefficient}

Let $\mathcal I=\{1,\ldots,n-1\}\setminus\{p\}$ be the internal
first-link indices.  Define
\[
 \beta_i=\frac{i}{p}\quad(1\le i<p),\qquad
 \beta_{p+j}=\frac{q-j}{q}\quad(1\le j<q).
\]
Products over empty ranges are one, and sums over empty ranges are zero.
At $\eps=0$, each discrete iterate
is block diagonal.  Write $a_i(m)=N_m(0)_{i,i+1}$ for its internal links,
and $d_m=\left.\partial_\eps N_m(\eps)_{p,p+1}\right|_{\eps=0}$.
For an upper triangular conjugator $R$ with diagonal entries $r_i>0$,
the first-link update is exactly
\[
 a_i(m+1)=\frac{r_i}{r_{i+1}}a_i(m),\qquad
 d_{m+1}=\frac{r_p}{r_{p+1}}d_m.
\]
Each background block has determinant one, and therefore its Cholesky
factor has determinant one.  If $\ell_i=\log r_i$, telescoping within
the left and right blocks gives
\[
 \sum_{i=1}^{p-1}\frac{i}{p}(\ell_i-\ell_{i+1})=-\ell_p,
 \qquad
 \sum_{j=1}^{q-1}\frac{q-j}{q}
       (\ell_{p+j}-\ell_{p+j+1})=\ell_{p+1}.
\]
For a singleton background block its Cholesky factor is $1$, so
$\ell_p=0$ when $p=1$ and $\ell_{p+1}=0$ when $q=1$; the corresponding
empty telescoping identity therefore still holds.
Since $d_0=1$ and all initial internal links equal one, this proves
\begin{equation}
 d_M\prod_{i\in\mathcal I}a_i(M)^{\beta_i}=1
 \label{eq:discrete-calibration}
\end{equation}
for every finite $M$.

The identical invariant holds for the continuous background.  Put
$a_i^{\mathrm f}(k)=Y_{M,0}(k)_{i,i+1}$ and
$v(k)=\left.\partial_\eps
Y_{M,\eps}(k)_{p,p+1}\right|_{\eps=0}$.
The diagonal generator is $C(Y)_{ii}/16$ and has trace zero on each
background block. On a singleton block, $Y=0$ and $C(Y)=0$, so its
diagonal generator and its empty weighted sum both vanish.
Applying the same weighted telescoping to the
first-link differential equations gives
\begin{equation}
 v(k)\prod_{i\in\mathcal I}a_i^{\mathrm f}(k)^{\beta_i}
 =d_M\prod_{i\in\mathcal I}a_i(M)^{\beta_i}=1.
 \label{eq:continuous-calibration}
\end{equation}
Thus the finite discrete prefix cancels exactly, before any limit in $M$.

Let $w_i$ denote the positive first links of $W_p\oplus W_q$ at the
internal indices.  Lemma~\ref{lem:background} gives
$a_i^{\mathrm f}(k)\sim w_i/\sqrt r$, where $r=k+1$.
The relevant exponent identity is
\[
 \sum_{i\in\mathcal I}\beta_i=\frac{n-2}{2}=2\gamma-1.
\]
Multiplying the asymptotic form of
\eqref{eq:continuous-calibration} by $\sqrt r$ therefore yields
\begin{equation}
 c_M=\prod_{i\in\mathcal I}w_i^{-\beta_i}=C_{p,q}.
 \label{eq:calibrated-amplitude}
\end{equation}
For completeness, $w_i(s)=2\sqrt{i(s-i)}$ is symmetric under
$i\mapsto s-i$.  Hence
\[
 \prod_{i=1}^{s-1}w_i(s)^{i/s}
 =\prod_{i=1}^{s-1}w_i(s)^{(s-i)/s}
 =\left(2^{s-1}(s-1)!\right)^{1/2}.
\]
This proves the equivalence of the product in
\eqref{eq:calibrated-amplitude} and the closed constant in
\eqref{eq:entrance-constant}.  In particular the physical coordinate
$r\eps^{1/\gamma}$ has the same entrance coefficient for every $M$.

\section{The positive reference trajectory and the joint limit}
\label{sec:joint-limit}

Applying Lemma~\ref{lem:strong-passage} with
\eqref{eq:full-first-variation} and
\eqref{eq:calibrated-amplitude} gives an ancient trajectory $w$ of $G$
with
\[
 w(s)=P+C_{p,q}e^{\gamma s}e+O(e^{2\gamma s})
 \quad(s\to-\infty).
\]
The space of matrices supported on the first superdiagonal is invariant
under $G$, contains $P$ and $e$, and is preserved by the integral equation
\eqref{eq:ancient-integral}.  Constructing its fixed point in this space
and using full-space uniqueness shows that $w$ is bidiagonal.
All its first links are positive for sufficiently negative $s$, and
\eqref{eq:rescaled-first-link} preserves their positivity.
Writing their squares as $u_i(x)$, with $x=e^s$, gives
\eqref{eq:reference} and the stated entrance data.

\begin{lemma}[Uniqueness from the stated entrance conditions]
\label{lem:reference-uniqueness}
The limit-only entrance conditions in Theorem~\ref{thm:main}, including
the prescribed positive coefficient $C_{p,q}^2$, determine at most one
positive solution of \eqref{eq:reference}.
\end{lemma}

\begin{proof}
Put $t=\log x$, $b=u_p$, and let $z$ collect the other coordinates
after subtraction of their prescribed background values.  Set
$\lambda_0=n/2$.  Near the background the equations have the form
\begin{equation}
 z'=Bz+h b+R(z,b),\qquad
 b'=b\bigl(\lambda_0+\ell_0(z)-b/4\bigr),\qquad
 R=O((\|z\|+|b|)^2).
 \label{eq:reference-splitting}
\end{equation}
Here $\ell_0(z)$ is the sum of the two adjacent internal deviations
divided by eight, omitting nonexistent neighbors. Indexing $h$ by the
corresponding internal links, its only nonzero entries are
$h_{p-1}=(p-1)/2$ and $h_{p+1}=(q-1)/2$ when those neighbors exist.
Each nonempty block
of $B$ is $\diag(4i(s-i))L_{s-1}/8$, where $L_{s-1}$ has diagonal
$-2$ and adjacent entries $1$.  It is similar to a symmetric negative
definite matrix, so $\|e^{Bt}\|\le K e^{-\alpha t}$ for $t\ge0$.
When $p=q=1$ the $z$ space is empty and the same argument reduces to the
scalar equation.

Consider any solution with $z(t)\to0$ and
$e^{-\lambda_0t}b(t)\to c=C_{p,q}^2$ as $t\to-\infty$.
Boundedness backward in time and stable variation of constants give
\[
 z(t)=\int_{-\infty}^t e^{B(t-r)}
             \bigl(hb(r)+R(z(r),b(r))\bigr)\,dr.
\]
On a sufficiently early half-line, smallness of $z,b$ and
$b=O(e^{\lambda_0t})$ imply
\[
 \|z(t)\|\le C e^{\lambda_0t}
       +K\eta\int_{-\infty}^t e^{-\alpha(t-r)}\|z(r)\|\,dr,
 \qquad K\eta/\alpha<1.
\]
Iterating the positive integral operator proves
$z=O(e^{\lambda_0t})$: its operator norm on bounded functions is
$K\eta/\alpha<1$, while its value on $e^{\lambda_0t}$ is
$(K\eta/(\alpha+\lambda_0))e^{\lambda_0t}$.
The scalar equation in \eqref{eq:reference-splitting} now yields
\[
 \log\frac{b(t)}{c e^{\lambda_0t}}
 =\int_{-\infty}^t\bigl(\ell_0(z(r))-b(r)/4\bigr)\,dr,
\]
and hence $b(t)=c e^{\lambda_0t}+O(e^{2\lambda_0t})$.
Substitution into the stable convolution gives
\[
 z(t)=c e^{\lambda_0t}(\lambda_0 I-B)^{-1}h
                  +O(e^{2\lambda_0t}).
\]
Thus the weak entrance data force the full strongest-direction
expansion for the linearization
$A_u=\left(\begin{smallmatrix}B&h\\0&\lambda_0\end{smallmatrix}\right)$.
The contraction argument in \eqref{eq:ancient-integral}, now with
$A_u$ and exponent $\lambda_0$, proves uniqueness on an early half-line.
Ordinary ODE uniqueness then proves the assertion on every common
existence interval.  No additional decay hypothesis has been imposed.
\end{proof}

\begin{lemma}[Continuation and endpoint limits]
\label{lem:reference-endpoints}
The positive reference trajectory extends to every $x>0$, and
$u_i(x)\to 4i(n-i)$ as $x\to\infty$.
\end{lemma}

\begin{proof}
Let $A_{n-1}$ have diagonal $2$ and adjacent entries $-1$, and put
$u_i^*=4i(n-i)$.  Then $A_{n-1}u^*=8\mathbf1$.
For $t=\log x$, the function
\[
 \mathcal V(u)=\sum_{i=1}^{n-1}
   \left(u_i-u_i^*-u_i^*\log\frac{u_i}{u_i^*}\right)
\]
has derivative
\[
 \frac{d}{dt}\mathcal V(u(t))
 =-\frac18(u-u^*)^T A_{n-1}(u-u^*).
\]
Its sublevel sets are compact subsets of the positive orthant, because
each summand tends to infinity at zero and at infinity.  The forward
trajectory therefore remains bounded and bounded away from the boundary,
and extends for all finite $t$.  Positive definiteness of $A_{n-1}$
makes $\|u-u^*\|^2$ integrable on every forward half-line.  Its derivative
is bounded on the compact sublevel set, so the disjoint-excursion
argument gives $u(t)\to u^*$.  Backward existence was already supplied
by the ancient trajectory.  Finally,
$\sum_{i=1}^{s-1}4i(s-i)=\frac23s(s^2-1)$ gives both reference-energy
endpoints in Theorem~\ref{thm:main}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Fix a compact $K\subset(0,\infty)$ and first fix a sufficiently large
integer $M$.  The continuous passage argument, its exact calibration,
and Lemmas~\ref{lem:reference-uniqueness}--\ref{lem:reference-endpoints}
give
\[
 Z_{M,\eps}\left(\gamma^{-1}\log(1/\eps)+s\right)
 \longrightarrow W(u(e^s))
\]
uniformly on each compact $s$-interval.
For $m=\lfloor x\eps^{-1/\gamma}\rfloor$, put $k=m-M$ and
$r=k+1$.  For small $\eps$, these times are nonnegative uniformly on
$K$, and
\[
 r\eps^{1/\gamma}=x+O((M+1)\eps^{1/\gamma}),\qquad
 \frac mr\longrightarrow1
\]
uniformly for $x\in K$.  Continuity of the reference trajectory on a
slightly larger compact window consequently gives, for this fixed $M$,
\begin{equation}
 \sup_{x\in K}\left\|\sqrt m\,Y_{M,\eps}(m-M)-W(u(x))\right\|_F
 \longrightarrow0.
 \label{eq:continuous-joint-limit}
\end{equation}

Lemma~\ref{lem:transfer} gives
\[
 \|N_m(\eps)-Y_{M,\eps}(m-M)\|_F
 \le C D_M\|Y_{M,\eps}(m-M)\|_F,
 \qquad D_M\le \frac{C'}{\sqrt{M+1}}.
\]
The continuous energy inequality $E_Y'\le-c E_Y^2$, together with
$E_Y(0)=\|N_M(\eps)\|_F^2\le C/(M+1)$ from
Lemma~\ref{lem:decay}, gives
$E_Y(k)\le C''/(M+k+1)$.  Thus $\sqrt m\,\|Y_{M,\eps}(m-M)\|_F$
is bounded uniformly in $M$ and $\eps$.  Alternatively, for each fixed
$M$ the same bound on the limiting supremum follows directly from
\eqref{eq:continuous-joint-limit}, whose limit is independent of $M$.
We obtain
\[
 \limsup_{\eps\to0}\sup_{x\in K}
 \left\|\sqrt m\,N_m(\eps)-W(u(x))\right\|_F\le C_K D_M.
\]
Now let $M\to\infty$.  This proves the matrix assertion with precisely
the order of limits stated above.  Taking squared Frobenius norms gives
the energy assertion, since each $T_m$ is unitarily similar to the
corresponding Aluthge iterate and $\|W(u)\|_F^2=\sum_i u_i$.
The endpoint assertions concern the reference curve and follow from
Lemma~\ref{lem:reference-endpoints} and the entrance limits.  They do not
enlarge the compact-window uniformity of the joint limit.
\end{proof}

\section{A worked unequal-block instance}\label{sec:example}
For $(p,q)=(2,3)$ the initial matrix is
\[
 T_0(\eps)=\begin{pmatrix}
 1&1&0&0&0\\0&1&\eps&0&0\\0&0&1&1&0\\0&0&0&1&1\\0&0&0&0&1
 \end{pmatrix}.
\]
The boundary first-link energies are $(4,0,8,8)$. The dominant matrix
amplitude grows at rate $\gamma=5/4$ in logarithmic time, giving
$x=m\eps^{4/5}$. Since $C_{23}=1/4$,
\[
 u_2(x)\sim x^{5/2}/16\quad(x\downarrow0).
\]
The full boundary spectrum is
\[
 \frac54,\ \frac34,\ -\frac14,\ -\frac34,\ -1,\ -1,
 -\frac74,\ -\frac74,\ -\frac52,\ -3.
\]
The second positive eigenvalue $3/4$ explains why stability of every
non-bridge coordinate would be a false premise. It disappears relative
to the $5/4$ mode under the time translation
$t_\eps=\gamma^{-1}\log(1/\eps)$ of Lemma~\ref{lem:strong-passage}. The reference
trajectory tends to $(16,24,24,16)$ at its other end; its energy connects
$20$ to $80$. These are exact endpoint values, not numerical evidence.

For comparison, $(p,q)=(1,1)$ gives $u(x)=4x/(4+x)$, with scalar entrance
coefficient one. This elementary consistency check follows from old exact
two-by-two formulas \cite{Takasaki} and is not proposed as a new result.

\section{Scope, further extensions, and assurance}\label{sec:assurance}
\subsection*{Scope and further directions}
The principal claim fixes block sizes, real positive single links, unit
internal links and the ordinary half forward transform. No dimension-uniform
estimate, general complex perturbation, multiple-link law, other transform
parameter, inverse dynamics, fixed-frame matrix profile or unproved rate is
asserted. General internal amplitudes and competing weak links require
separate calibration and control. Earlier local constructions and broader
partition claims are retained separately and are not needed for this theorem.

\subsection*{Research standard, status and verification}
Preparation follows AIM-R v2.6 Accepted \cite{AIMR}. The principal result is
a candidate theorem: it has a written inspectable argument and documented
adversarial AI review of the full written argument, but lacks the established-status verification coverage
required by that standard. The argument is analytical; floating-point
examples are not premises. Its trust base includes the stated matrix
factorizations, canonical Hadamard geometry and finite-dimensional
$\mathfrak{sl}_2$ decomposition, with the concrete differential and ladder
calculation supplied above. The report maps proof components to exact
support and review scope. No formalization is claimed.

\subsection*{AI assistance and actual human assessment}
Robert Barritz directed the scope and commissioned preparation and checks,
and retains responsibility for release decisions and corrections. OpenAI
Codex assisted mathematical development, checking and exposition. Claude
(Anthropic) provided adversarial AI review of the earlier component and
the full candidate proof in Draft 1; the report records its scope and
this revision's clarifications. The recorded technical checks are AI-based;
no human mathematical examination is claimed. Fresh-context understandability
assessments are recorded separately for their exact editions and do not
constitute human peer review.

\subsection*{Tools and computational resources}
Python with NumPy was used for illustrative finite diagnostics and artifact
checks; independent reviewer diagnostics also used SciPy and mpmath. Those computations
use floating-point arithmetic and do not certify the universal theorem.
The analytical proof can be inspected without a solver, network connection
or external AI service. LaTeX and PDF tools served typesetting and artifact
inspection. Software roles and carried-forward versus newly executed checks
are distinguished in the report.

\subsection*{Reproducibility and supporting material}
The companion is \texttt{ALUTHGE\_CROSSOVER\_SUPPORT\_VERSION\_2.zip}. Its
\texttt{README.txt} identifies the editable source project, exact claim and
coverage map, review evidence, and
\path{Verification_and_Reproducibility_Report_VERSION_2.txt}.
The support distinguishes reading the proof, verifying identities and
running illustrative diagnostics. An identity check establishes file custody,
not mathematical correctness. The report records the assurance and repository status of this exact edition.

\subsection*{Reuse and declarations}
Original article text and original supporting material are offered under
CC0 1.0; third-party material retains its rights and attribution.

\subsection*{Corrections}
Robert Barritz retains correction responsibility. Reports should identify
the edition and affected statement and may use
\url{https://tally.so/r/XxVr7O}. Released editions, if any, will be preserved
and substantive corrections linked to the affected version under AIM-R's
documented correction process.

\end{document}